\documentclass[11pt]{amsart}
\usepackage{amsmath,amssymb,booktabs,tikz,hyperref}
\hypersetup{hidelinks}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\author{Pragyaan Gaur}
\address{Department of Physics, National Institute of Technology Agartala, Jirania, Agartala, Tripura 799046, India}
\email{pragyaangaur12@gmail.com}
\date{16 December 2026}
\begin{document}
\emergencystretch=3em
\title[A short arc separation lemma]{A short arc separation lemma for integer\\ optimization with sine interactions}
\begin{abstract}
Consider integer variables in intervals of bounded width
with a negative quadratic term at each site, a reward
for downward jumps and weak pair interactions proportional
to the sine of the angular separation. We give an exact
polynomial algorithm on a regular angular grid of bounded
total length. A separation lemma bounds the number of
locally competitive strings by comparing two strings and
swapping intervals. The proof uses alternating runs,
summation by parts and determinants of partial sums.
The application motivating the lemma is the optimization
of convex hulls of regular polygon chains.
\end{abstract}
\maketitle

\section{Problem}
Let $k\ge10^4$, $t=\pi/k$, and let $1\le m\le2k$.
At $1\le i\le m$ choose an integer $P_i$ in a prescribed
nonempty integer interval of diameter at most $500$,
with $|P_i|\le k^2$. Put $u_i=(\cos(it),\sin(it))$,
$V(P)=\sum_i P_i u_i$ and $x_+=\max(x,0)$. Maximize
\begin{equation}\label{energy}
 \begin{split}
 Q(P)={}&\sum_i(-P_i^2+a_iP_i)
       +\beta\sum_{i<m}(P_i-P_{i+1})_+\\
   &+\kappa\sum_{i<j}\det(u_i,u_j)P_iP_j,
 \end{split}
\end{equation}
where $0\le\beta\le0.30$, $1/k\le\kappa\le4/k$
and the $a_i$ are arbitrary real numbers.
\begin{theorem}\label{main}
The maximum and all maximizing strings of \eqref{energy}
can be found in polynomially many real arithmetic
operations and comparisons in $k$, given the grid vectors.
The number of maximizing strings is polynomially bounded.
\end{theorem}
The exponent obtained here is large. The point is exact
separation even in the presence of ties. Only the auxiliary
fields are discretized. Objective comparisons use the
original coefficients. The term for downward jumps arises
when a pair of consecutive directions can be skipped in
a chain of the type studied in \cite{Tiles}. In prefix
coordinates the sine interaction is weak and positive
on short intervals. The reward for downward jumps has
mixed differences of the opposite sign.

\section{Two competing strings}
Restrict to any contiguous interval $I$ of at most
$\lfloor k/1000\rfloor$ positions. Use the same functional
with only internal terms, and optionally fix the two end
values. Any external linear field can be absorbed into
the $a_i$. Put $\epsilon=k^{-12}$.
Call a string competitive if its score is within $\epsilon$
of the optimum for this fixed problem.

\begin{lemma}\label{separate}
Two different competitive strings with the same end
values satisfy $|V(P)-V(P')|>k^{-10}$, using only the
positions in $I$.
\end{lemma}
\begin{proof}
Write $\Delta_i=P_i-P'_i$. First, $|\Delta_i|\le1$.
With other positions held fixed, the smooth part at $i$
is a constant minus $(P_i-M_i)^2$ where
\[
 2M_i=a_i+\kappa\sum_{j\ne i}\sin(|j-i|t)P_j.
\]
The two centres $M_i,M'_i$ differ by at most
$(2/k)(k/1000)(\pi/1000)500<0.01$.
Changing a single coordinate by one costs at most
$\beta$ in the jump terms, since one can only increase
while the other can only decrease. If $\Delta_i\ge2$,
decreasing $P_i$ and increasing $P'_i$ are feasible
in their respective strings. Hence
\[
   2(P_i-M_i)-1\le\beta+\epsilon,\qquad
   2(M'_i-P'_i)-1\le\beta+\epsilon ,
\]
an impossibility. The reversed comparison is identical.

\medskip\noindent\textit{Swapping an interval.}
Take cuts between successive entries wherever
$\Delta_i\Delta_{i+1}\ge0$, including also the two outer
cuts. Let $R_p$ denote the sum of $\Delta_i u_i$ before
cut $p$, and $T$ the full sum. Suppose $|T|\le k^{-10}$.
For two cuts $p<q$, exchange the part between them in
the two strings. The end values remain fixed.
The sum of unary terms is unchanged. The sum of jump
terms cannot decrease, since for $x\le y$ and $u\le v$
\[
          (x-u)_++(y-v)_+\le(x-v)_++(y-u)_+ .
\]
This follows by monotonicity of $(z-u)_+-(z-v)_+$.
At a cut with a zero difference the jump sum is unchanged.
The old sum of pair terms minus the new one, divided by
$\kappa$, is
\begin{align*}
 &\det(R_p,R_q-R_p)+\det(R_q-R_p,T-R_q)\\
 &\qquad=2\det(R_p,R_q)+\det(R_q-R_p,T).
\end{align*}
Both strings were competitive. Therefore, using
$|R_q-R_p|\le k$,
\begin{equation}\label{orient}
           \det(R_p,R_q)\ge-\epsilon/\kappa-k^{-9}/2
                                    \ge-k^{-8}.
\end{equation}

\medskip\noindent\textit{Alternating runs.}
Rotate so that the directions on $I$ are in $[0,\pi/1000]$.
Exchange the names of the strings if needed so the first
nonzero difference is positive. Consecutive nonzero entries
between cuts alternate. Call each such block a run, ignoring
zero entries. A run of even length starting positive has
vector equal to a sum of
\[
                  d_i=u_i-u_{i+1}
\]
at alternate indices. Each $d_i$ has length $2\sin(t/2)$
and angle $it+t/2-\pi/2$ in the original coordinates.
In the rotated coordinates these vectors point within
$0.004$ of vertically down, and later ones have strictly
larger angles. An odd run starting positive has vector
equal to such a sum plus the final unit vector. Starting
negative negates the formula. Across all runs, the sum
of the lengths of all paired differences is below $0.004$.

Let $s_i$ be the cumulative sum of the integer differences
through index $i$. If at some cut the cumulative sum is
zero, all earlier cumulative sums are nonnegative, and
some are positive, summation by parts gives
\begin{equation}\label{down}
               R_p=\sum_{i\text{ before }p}s_i d_i .
\end{equation}
The last coefficient is zero. Thus $R_p$ points down
within $0.004$ and has magnitude at least $1/k$.

Suppose the cumulative sum ever becomes negative.
The first time must be at the start of a negative-first
run with zero cumulative sum immediately before it.
Call this cut $p$. Formula \eqref{down} applies since
the first difference was positive.
If an odd run occurred earlier, the first such run started
positive, as all preceding runs were even. At its end
the vector has horizontal component at least $0.99$
and vertical component of magnitude below $0.01$.
Its determinant with $R_p$ is below $-0.9/k$,
contradicting \eqref{orient}.

Otherwise all preceding runs were positive-first even
runs. If the new run is odd, its vector is within $0.01$
of $(-1,0)$, giving determinant below $-0.9/k$ with
$R_p$ in that order ($R_p$ first).
If it is even, its vector is a negative sum of later
$d_j$. Every pair across the two sums gives
\[
          \det(d_i,-d_j)=-2(1-\cos t)\sin((j-i)t)
                                      \le-1/k^3 .
\]
There is at least one pair. In both cases the cut at
the end of the new run contradicts \eqref{orient}.

Thus all $s_i\ge0$. At the last index $l$ summation by
parts gives
\[
               T=s_lu_l+\sum_{i<l}s_i d_i .
\]
If some earlier $s_i>0$, project on the right normal to
$u_l$ to get $|T|\ge1/k$. Otherwise the only difference
is the final one. This contradicts the assumed small
total in all cases.
\end{proof}

\section{An exact algorithm}
Split the string into consecutive blocks of at most
$\lfloor k/1000\rfloor$ positions, using fewer than $2300$
blocks by filling each before starting the next.
Inside each block use a binary interval tree. For an
interval $I$ write $Q_I$ for the internal score. We build
a polynomial list containing every optimum for
\begin{equation}\label{field}
               Q_I(P)+E\cdot V(P)
\end{equation}
for every fixed pair of admissible end entries and every
external vector with coordinates bounded in magnitude by
\[
                R_I=1+10k(m-|I|).
\]
We also allow an extra unit of field on the grid for
rounding in the construction below.

For a singleton store all choices. At a parent take all
concatenations of child lists. For fixed outside end values
and field $E$ in the stated box, every maximizing string
occurs among the concatenations. Indeed fixing the other
child gives an additional field from the determinant with
that child's vector sum, of norm at most
$\kappa k^2$ times its length in positions. The jump
across the split is fixed once the child endpoints are
fixed. Thus the required field magnitude is within the
child bound, even for a parent grid point up to one unit
outside the box. This proves the coverage assertion before
pruning, using the induction hypothesis.

For each pair of end values and each grid point of mesh
$k^{-18}$ in the box enlarged by one, retain every
concatenation within $\epsilon$ of the largest score at
that grid point for those ends. Take the union.
The maximum used is exact by the preceding argument.
Rounding a field changes any score by at most
$2k^{-18}k^3$, since a short interval has at most $k$
entries. Twice this error is below $\epsilon$, so no
required maximizer is lost. At each grid point and pair
of end values the retained vectors have mutual distances
above $k^{-10}$ by Lemma~\ref{separate}. All are in the
disk of radius $k^3$, so packing disjoint disks of radius
$k^{-10}/2$ gives a polynomial bound on their number.
The number of grid points is polynomial as well. This
completes the induction.

Finally enumerate the Cartesian product of the block
lists and compare full scores exactly. It has polynomial
size because the block count is absolutely bounded.
Every global optimum occurs by fixing the other blocks
and applying the same external field bound, including
the fixed end values for all jump terms across cuts.
This proves Theorem~\ref{main}.

The file \texttt{Item21ArcDP.lean} checks the exchange
identity, the inequality for the positive part, coordinate
and determinant bounds, summation by parts and the
determinant of two successive-vector differences.
The separation and algorithmic arguments remain written
proofs.

\end{document}